\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=28mm]{geometry}
\usepackage{amssymb,booktabs}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{
  pdftitle={Uniform Paired Palettes for Vizing's Conjecture: Symplectic, Paley, Dense Strongly Regular, and Random Graphs},
  pdfauthor={Shiwei Chen},
  pdfsubject={Domination in Cartesian products of finite graphs},
  pdfkeywords={Vizing's conjecture, domination, paired palettes, strongly regular graphs, random graphs}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\DeclareMathOperator{\Sp}{Sp}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Bin}{Bin}
\DeclareMathOperator{\PAL}{PAL}
\newcommand{\E}{\mathbb E}
\newcommand{\F}{\mathbb F}
\newcommand{\one}{\mathbf 1}
\newcommand{\JJ}{\mathbf J}
\newcommand{\cJ}{\mathcal J}
\newcommand{\cB}{\mathcal B}
\newcommand{\mm}{\mathbin{\square}}
\newcommand{\ce}[1]{\lceil #1\rceil}
\newcommand{\fl}[1]{\lfloor #1\rfloor}
\newcommand{\diff}{\setminus}
\newcommand{\oo}{\varnothing}
\newcommand{\Law}{\mathcal U}

\begin{document}
\title[Uniform paired palettes for Vizing's conjecture]
{Uniform Paired Palettes for Vizing's Conjecture:\\
Symplectic, Paley, Dense Strongly Regular,\\
and Random Graphs}
\author{Shiwei Chen}
\address{Nanjing Tech University, Nanjing 211816, China}
\email{zabc@njtech.edu.cn}
\thanks{ORCID: \href{https://orcid.org/0009-0001-2523-700X}{0009-0001-2523-700X}}
\date{December 22, 2026}
\subjclass[2020]{Primary 05C69; Secondary 05C76, 05C80, 05E30}
\keywords{Cartesian product, domination, Vizing's conjecture, strongly regular graph, Paley graph, random graph}

\begin{abstract}
We prove Vizing's domination inequality against every finite partner
for every binary symplectic graph and every Paley graph. The same
conclusion holds for strongly regular graphs of degree at least half
the number of other vertices and domination number at least 31, and
at any fixed positive density above a suitable domination threshold.
A single random graph $G(n,p)$ works simultaneously against all
partners with high probability if
$p n^{2/3}/(\log n)^2\to\infty$ and $p\le 1-\varepsilon$.
In each case we construct a finite law that projects onto two
dominating sets at a time, with a uniform prescribed vertex, arbitrary
row prices and partial targets. A packing criterion gives a lower
density obstruction to the normalized neighbourhood construction.
Three exact certificates separate a wider clipped rule from general
directed signals.
\end{abstract}
\maketitle

\section{One factor, all partners}

Vizing's conjecture \cite{Vizing} asks whether
$\gamma(G\mm H)\ge\gamma(G)\gamma(H)$ for all finite simple graphs.
Here $\gamma$ is the minimum size of a dominating set, and an edge of
the Cartesian product changes one coordinate along an edge while
fixing the other. We study a stronger question: can the same finite
collection of local rules project every dominating placement onto the
first factor, with a prescribed distribution of the columns that
the projection must retain?

Fix a nonempty graph $H$ on $Y$, write $n=|Y|$ and call
$h=\gamma(H)$ its rank. Write $N(x)$ for an open neighbourhood,
$N[x]$ for a closed one, $N[T]=\bigcup_{x\in T}N[x]$, and
$M(T)=Y\diff N[T]$. A placement has marks $T_x\subseteq Y$ in
each row $x$ of a graph $G$. For a set $R\subseteq V(G)$ of target
rows, domination of $R\times Y$ means exactly that
\[
 M(T_x)\subseteq\bigcup_{z\sim_G x}T_z\qquad(x\in R).
\]
For prices $w_x\ge0$, let $b_y(w)$ be the minimum price of a row set
dominating $R$ in $G$ and containing $F_y=\{x:y\in T_x\}$.
The \emph{uniform anchored inequality} is
\begin{equation}\label{eq:anchor}
             \frac hn\sum_{y\in Y} b_y(w)
                  \le \sum_{x\in V(G)}w_x|T_x|.
\end{equation}
A palette $\PAL_k$ is a list of $kh$ row sets dominating $R$,
with repetitions allowed, in which $x$ occurs at most $k|T_x|$
times. In a \emph{uniform paired palette}, the sets come in pairs.
Both members contain a prescribed fibre $F_y$, and each $y$
prescribes equally many pairs.

Write $\Law(H)$ for the existence of a rational, uniformly pinned
signal law as in Section~\ref{sec:signals}. It implies
\eqref{eq:anchor} and a uniform paired palette with one positive integer
$k=k(H)$ for all partners, placements and targets. In particular,
taking $R=V(G)$ and unit prices gives Vizing's full product bound,
since each $b_y\ge\gamma(G)$ and the right side counts the marks.

\subsection{Main results}
We give the statements together; the dense estimates will also
handle the large ranks in the two algebraic families.

\begin{theorem}[Binary symplectic graphs]\label{th:sp}
Let $d\ge2$ be even. On the nonzero vectors of $\F_2^d$ join two
vectors when their pairing under a nondegenerate alternating form
is one. The resulting graph $\Sp(d,2)$ has rank $d-1$ and satisfies
$\Law$. For $d\ge6$ it has no clique separator.
\end{theorem}

\begin{theorem}[Half density]\label{th:dense}
Suppose $H$ is $D$-regular, $D\ge(n-1)/2$ and $h\ge31$.
Then $\Law(H)$ holds if all distinct pairs have a common value of
the open codegree, or more generally if $H$ is strongly regular,
allowing different codegrees $\lambda$ and $\mu$ on edges and
nonedges. No transitivity is required.
\end{theorem}

All logarithms are natural. For positive sequences we use
$a_n\ll b_n$ (equivalently $b_n\gg a_n$) to mean $a_n/b_n\to0$.

\begin{theorem}[Positive density and irregular factors]\label{th:fixed}
For each $c>0$ there is an $h_0(c)$ such that every strongly
regular graph of degree $D\ge cn$ and rank $h\ge h_0(c)$ satisfies
$\Law$. More generally, let $D_x=|N(x)|$, $d=\min_x D_x$ and
$\kappa_{xy}=n|N(x)\cap N(y)|/(D_xD_y)$. Along any sequence with
$d\ge cn$ and $h\to\infty$, the conclusion holds eventually if
\[
 \min_{v\sim x}|N(v)\diff N[x]|\gg h\log h,\qquad
 k_0\le\kappa_{xy}\le 1+o(h^{-2})\quad(x\ne y)
\]
for some fixed $k_0>0$, the minimum being over ordered edges.
\end{theorem}

\begin{theorem}[Paley graphs]\label{th:paley}
For every prime power $q\equiv1\pmod4$, the graph $P(q)$ on
$\F_q$ with adjacency given by nonzero square differences satisfies
$\Law$, with no restriction on its rank.
\end{theorem}

\begin{theorem}[One random factor]\label{th:random}
Fix $\varepsilon>0$. If
\begin{equation}\label{eq:range}
              n^{-2/3}(\log n)^2\ll p\le1-\varepsilon ,
\end{equation}
then $\Pr_{H\sim G(n,p)}(\Law(H))\to1$. In particular, with
probability tending to one a single $H$ satisfies
$\gamma(G\mm H)\ge h\gamma(G)$ simultaneously for every finite $G$.
\end{theorem}

The order of the quantifiers matters. Contractor and Krop
\cite[Theorem~2.1]{CK} proved the product bound when both orders
are at least the product of the ranks, obtaining an almost-all-pairs
result. Even after sampling a large $H$, a partner can have rank
greater than $n/h$. Our random event is defined entirely on $H$.
The strict lower condition in \eqref{eq:range} is relevant to a
second moment; at equality its normalized excess has lower limit at
least $1/729$.

\subsection{Relation to earlier work}
The survey of Bre\v{s}ar et al.\ \cite[Sections~6--7]{survey}
discusses small ranks and two-factor degree conditions.
Sun's rank-three theorem \cite{Sun} already gives ordinary Vizing
for $\Sp(4,2)$ and for the rank-three Paley graphs of order at
most 25; the remaining smaller ranks are classical as well.
For arbitrary graphs, Clark and Suen \cite{CS} proved half the
product, and Zerbib \cite{Zerbib} added half the larger rank.
Aliabadi and Krop \cite{AK} proved a $2/3$ bound; Yu
\cite[Theorem~1]{Yu} gives a strict $149/200$ bound for nonempty graphs.

The fixed-law and fixed-anchor formulations are due to Wu and Peng
\cite[Theorems~2.2--2.3]{WP}. Their Theorems~4.1 and 4.3 treat
prescribed independent roots and the packing-number-plus-one case;
Theorems~6.1 and 6.3 give rank-four families, including a uniform
law, and Proposition~6.4 gives a connected rank lift. Han \cite{Han}
gives small-order rank-four certificates and bounds for static
reception. Doublet \cite[Theorems~1.1--1.3]{Doublet} treats two
rank-four factors and, with unrestricted partner, rank four through
order twelve. We use his two-level independent-set extraction and
fractional occurrence argument \cite[Lemma~4.1 and Proposition~4.3]{Doublet}.

Our construction chooses two nested sets around a single random
vertex. The small set must usually avoid the marks of a row; the
large set must meet what that row misses. A simultaneous enlargement
enforces the singleton constraints. We then balance the one-point
costs exactly. When there are many misses, a different estimate is
useful: two marks in the same set pay only once. That saving pays
for the chance of missing the entire residual set.

Sections~\ref{sec:dense}--\ref{sec:random} prove the five theorems.
Sections~\ref{sec:packing}--\ref{sec:separation} identify restrictions
that cannot hold in general and give three graphs where allowing
more flexible messages restores the full mass. The finite calculations
are part of the proofs; Section~\ref{sec:replay} describes their
exact verification.

\section{Paired signals and the two savings}\label{sec:signals}

A star consists of a centre $T\subseteq Y$ and a family $\cJ$ of
supplier labels $S\subseteq Y$. It is admissible if their union $U$
contains $M(T)$. Empty labels and the empty family are allowed.
An atom is a table $F:2^Y\times2^Y\to\{0,1,2\}$. We work in doubled
units: its bill is
\[
 b_F(T,\cJ)=\max\left\{\max_{S\in\cJ}F(T,S),\
                         2-\max_{S\in\cJ}F(S,T)\right\},
 \qquad \max\oo=0
\]
for each signal maximum. Repeating suppliers has no effect.
The unrestricted directed signal test is
\begin{equation}\label{eq:lp}
 \lambda_F\ge0,\qquad \sum_F\lambda_F=h,\qquad
 \sum_F\lambda_F b_F(T,\cJ)\le2|T|
       \quad\text{on every admissible star}.
\end{equation}
Equivalently a column is a pair of nested Boolean tables
$\ell=[F=2]\le u=[F\ge1]$, where brackets denote indicators.
The bill is the sum of two indicators: an outgoing $\ell$ or no
incoming $u$, and an outgoing $u$ or no incoming $\ell$.
Neither test adds receipts from different neighbours.

Normalize the masses to probabilities $\lambda_F/h$, allowing
copies of a table. A pin $P\in Y$ attached to a copy requires
$F(T,S)=2$ whenever $P\in T$, for every $S$. Write $\pi$ for its law.
Thus $\Law(H)$ asks for a rational solution of \eqref{eq:lp}
with rationally split copies and uniform $\pi$.

\begin{lemma}[Extraction]\label{lem:extract}
A rational solution of \eqref{eq:lp} yields finite paired outputs
with the stated load bound on every partial placement. With pins,
\[
 h\sum_y\pi_y b_y(w)\le\sum_x w_x|T_x|.
\]
\end{lemma}
\begin{proof}
We adapt Doublet's pairing and price argument
\cite[Lemma~4.1 and Proposition~4.3]{Doublet} to partial targets.
On any supported table $F(\oo,S)=0$ for all $S$: test the empty
centre with suppliers $S,Y$. Append a formal empty neighbour to
each row. Charge targets their bills, and other rows only the
outgoing maximum. The latter charge is bounded in expectation by
adding $Y$ as a supplier for the budget comparison alone.
In particular every charge $c_x$ has mean at most $2|T_x|/h$.
The formal neighbour ensures $c_x=2$ on $F_P$, even off target.

Let $X=\{x:c_x=2\}$ and $Z=\{x:c_x\ge1\}$. A target charged zero
has a real neighbour in $X$; one charged one has a real neighbour
in $Z$. Indeed a positive incoming signal comes from a real
neighbour who pays at least that much. Take a maximal independent
set $I$ of $G[R\diff N_G[X]]$. It lies in $Z\diff X$. Then
\[
                 X\cup I,\qquad Z\diff I
\]
both dominate $R$. For the first set use maximality; for the second,
each removed row has a neighbour in $Z\diff I$ by independence,
and targets outside $Z$ see $X$. Both retain $F_P$ when there is
a pin. Their incidence vectors add to $(c_x)_x$. This includes
isolated rows, disconnected partners, and $R=\oo$ or $G$ empty.

The combined price is at least $2b_P(w)$. Take expectations and
multiply by $h/2$. For the palette, choose a multiple $m$ of $h$
clearing the denominators of the copy probabilities, also divisible
by $n$ for uniform pins. Use $m$ samples with exactly those
multiplicities. The $2m=kh$ outputs have load at most $k|T_x|$
at $x$, where $k=2m/h$ is independent of $G$.
\end{proof}

\subsection{Clipping at singleton destinations}
Suppose $h\ge2$. Put $C(S)=\bigcap_{y\in S} N[y]$.
Take a rational law with
\[
 \begin{gathered}
 P\in B\subseteq A\subseteq N[P],\qquad C(B)\subseteq A,\qquad C(A)\subseteq B,\\
 \Pr(x\in A)+\Pr(x\in B)=2/h\quad(x\in Y).
 \end{gathered}
\]
The last condition is normalization; the middle two are the
cross-closures. Put $e(S)=[S\cap A\ne\oo]+[S\cap B\ne\oo]$,
abbreviating $e(\{x\})$ to $e(x)$. For $2\le t=|T|<h$ write
$u=h-t$ and $M=M(T)$. If $|M|\ge2$, test $J=M$. If $M=\{y\}$,
test \emph{every} $J=\{y,z\}$ with $z\ne y$, including $z\in T$.
Our sufficient inequality is
\begin{equation}\label{eq:saving}
\begin{split}
 L(T,J)={}&\Pr(B\cap T=\oo,\ A\cap J\ne\oo)\\
          &+\Pr(A\cap T=\oo,\ B\cap J\ne\oo)\ \ge\ 2u/h .
\end{split}
\end{equation}

\begin{lemma}\label{lem:clip}
Under these conditions the following sender, with total mass $h$,
satisfies \eqref{eq:lp}:
\begin{equation}\label{eq:clip}
 F(S,T)=
 \begin{cases}
  2[P\in S],&T=\oo,\\
  \max\{2[P\in S],\min(e(S),2-e(T))\},&|T|=1,\\
  e(S),&|T|\ge2.
 \end{cases}
\end{equation}
\end{lemma}
\begin{proof}
Nestedness gives $e(U)=\max_{S\in\cJ}e(S)$. At a nonempty centre
the outgoing maximum is at most $e(T)$ and the incoming maximum
at least $\min(e(U),2-e(T))$. Thus the bill is at most
$\cB(T,U)=\max(e(T),2-e(U))$. The saving $2-\cB(T,U)$ is the
sum of the two indicators in \eqref{eq:saving}, increasing in $U$.
For $2\le t<h$ and $|U|\ge2$ this proves the required bound.
A single supplier $U$ of size at least two attains $\cB(T,U)$:
it elicits $e(T)$ and sends at most $e(U)$.

An empty centre is free since some supplier contains the pin.
At $T=\{x\}$, if $x\notin A$, then $x\notin C(B)$ and a point
of $B$ is missed. If $x\in A\diff B$, then $x\notin C(A)$ and
a point of $A$ is missed. Thus the bill is at most $e(x)$ in
both cases, as it is when $x\in B$.

It remains to consider $2\le t<h$ with $U=M=\{y\}$. Adding $y$
dominates, so $t=h-1$. The incoming maximum is $e(y)$. If it is
positive, $P\notin T$ since $y$ is missed and $A\subseteq N[P]$.
All outgoing signals to $\oo,\{y\}$ are therefore at most $2-e(y)$,
also true if $e(y)=0$. The exact bill $2-e(y)$ has mean $2t/h$.
Centres of size at least $h$ can always pay two. For $h=2$ only the
empty, singleton and heavy cases arise.
\end{proof}

\subsection{Balancing at each vertex}
The following construction does not assume regularity. Let $\pi$
be a rational pin law with $s_x=\pi(N(x))>0$. Choose rational
$0<b\le a$ with $a/h\le\min_x s_x$. At each $x\in N(P)$ use
nested coins with probabilities $a/(hs_x),b/(hs_x)$ for the outer
and inner samples, independently between points. Write
$A^\circ,B^\circ$ for these open samples. The unconditional
inclusion probabilities are $a/h,b/h$ since the available pins
have mass $s_x$. Adjoin the pin to both, obtaining $A_0,B_0$.
Optionally replace both by $N[P]$ on an event of probability at most
$\xi$, using a deterministic function of the finite sample or
rational conditional probabilities. Now complete simultaneously:
\[
        A'=A_0\cup C(B_0),\qquad B=B_0\cup C(A_0).
\]
Since $C$ reverses inclusion, $C(A_0)\subseteq C(B_0)\subseteq
N[P]$, and $B\subseteq A'$ with both cross-closures.
The probability of a new completion point $x$ in either specified
layer is at most
\begin{equation}\label{eq:eta}
 \eta_x=\sum_{v\in N(x)}\pi_v
 \prod_{z\in N(v)\diff N[x]}\left(1-\frac{b}{hs_z}\right).
\end{equation}
Indeed all those inner coins must fail. Replacement creates no new
completion point.

Suppose $\pi(N[x])\ge2/h$ and
$(a+b)/h+2(\pi_x+\xi+\eta_x)\le2/h$ for all $x$.
When $x\in N[P]\diff A'$, add $x$ to $A'$ with probability
\begin{equation}\label{eq:cal}
 \frac{2/h-\Pr(x\in B)-\Pr(x\in A')}
      {\pi(N[x])-\Pr(x\in A')}.
\end{equation}
The numerator is nonnegative, and the denominator exceeds it by
$\pi(N[x])-2/h+\Pr(x\in B)\ge0$. Use zero if both vanish.
This gives the exact marginals with a finite rational law.
Enlarging $A'$ to $A$ preserves $C(B)\subseteq A$ and shrinks $C(A)$.

This preservation does not imply monotonicity of the pointwise
saving in \eqref{eq:saving}. On $C_7$ with cyclic labels take
$P=0$, $A'=B=\{0,1\}$, $T=\{3,6\}$, $M=\{1\}$ and $J=\{1,6\}$.
Adding $6$ to $A'$ preserves both cross-closures but reduces the
saving from two to one. We use monotonicity only for the first
event at fixed $B$, or charge losses separately.

\subsection{Miss probabilities and duplicate hits}
Set $\kappa_{xy}=\pi(N(x)\cap N(y))/(s_xs_y)$ for $x\ne y$.
The joint probabilities in $A^\circ$ and across $A^\circ,B^\circ$
are respectively $\kappa_{xy}a^2/h^2$ and $\kappa_{xy}ab/h^2$.
For $S$ of size $m>0$ put
\[
 v(S)=\Var_P\left(\frac1m\sum_{x\in S\cap N(P)}s_x^{-1}\right).
\]
The sample of open marginal $z/h$, $z=a,b$, misses $S$ with
probability at most $W/(1+W)$, where either applicable choice works:
\begin{equation}\label{eq:variance}
 W=\frac{h}{zm}+v(S),\qquad
 W=\frac{h}{zm}+\epsilon \quad
       (\kappa_{xy}\le1+\epsilon,\ \epsilon\ge0).
\end{equation}
The hit count has mean $zm/h$. Its variance is at most $W$ times
the squared mean, by conditioning on $P$ and bounding conditional
variance by conditional mean, or by expanding the second moment
over distinct pairs. Apply Cauchy--Schwarz to the count times its
positive indicator.

The sum of the two mark-hit probabilities, $\E e(T)$, is at most
$2t/h-\sigma(T)$, where
$\sigma(T)=\E(|A^\circ\cap T|-1)_+$. Indeed every duplicate hit
in the original outer sample is still redundant after enlargement.
Consequently \eqref{eq:saving} follows if
\begin{equation}\label{eq:collision}
 \Pr(A\cap M=\oo)+\Pr(B\cap M=\oo)\le\sigma(T).
\end{equation}
One can restrict both miss events to $P\notin T$: pointwise
$\cB(T,J)-e(T)$ vanishes on $P\in T$ and elsewhere is at most the
sum of the two miss indicators. This uses the unconditional estimate
on $\E e(T)$ just once.

\subsection{The wider clipped test}\label{sub:wide}
Call $y$ critical if some $(h-1)$-set misses just $y$, and let
$W_y$ be the union of all such witnesses, empty if there are none.
For $h\ge3$ we will also consider \eqref{eq:lp} with sender
\eqref{eq:clip} subject only to
\begin{equation}\label{eq:wide}
             P\in B\subseteq A\subseteq\{y:P\notin W_y\}.
\end{equation}
This contains the neighbourhood choice, and imposes no marginal or
closure constraints. Its exact tests at $0<t<h$ are $\cB(T,M)$ if
$|M|\ge2$, and otherwise $2-e(y)$ and all
$\cB(T,\{y,z\})$, $z\ne y$. Indeed the single-supplier calculation
in Lemma~\ref{lem:clip} uses only that $y\in A$ excludes $P\in T$
when $M=\{y\}$; this follows from \eqref{eq:wide}. The envelope
$\cB$ is attained for one supplier of size at least two and decreases
under enlarging the union. Empty and heavy centres still fit.

\section{Density and codegrees}\label{sec:dense}

All pins in the positive results below are uniform. In particular
$s_x=D_x/n$.

\begin{proposition}[A finite test]\label{prop:dense}
Suppose $h\ge31$, $D_x\ge(n-1)/2$ for all $x$, and
\[
 |N(v)\diff N[x]|\ge16h^3\quad(v\sim x),\qquad
 |\kappa_{xy}-1|\le5/h^2\quad(x\ne y).
\]
Take both orders of each edge. Suppose also that $v(M(T))\le h^{-2}$
for each two-mark set $T$, or that $\kappa_{xy}\le1+h^{-2}$ for
all distinct $x,y$. Then $\Law(H)$ holds.
\end{proposition}

\begin{proof}
A residual needing $u$ more centres has size at least $2^u-1$:
by averaging, some closed neighbourhood covers strictly more than
half of any nonempty residual, leaving at most $(m-1)/2$ of its
$m$ points. Reverse this recursion, starting with one point for
$u=1$. Hence $m=|M(T)|\ge2^u-1$ and $n\ge2^h-1$.

Use $a=31/16$, $b=1/h$ and no replacement. Every inner coin is
at least $1/h^2$, so $\eta_x\le e^{-16h}<h^{-6}$. Since
$1/n\le h^{-4}$ and $a+1/h+2(h^{-3}+h^{-5})<2$, the calibration
\eqref{eq:cal} applies. The resulting estimates are
\[
 \Pr(x\in B)\le\frac{33}{32h^2},\qquad
 \frac{373}{100h^2}\le\Pr(x,y\in A^\circ)\le\frac4{h^2}
      \quad(x\ne y),
\]
using $a^2(1\pm5/h^2)$ for the pair bounds after scaling by $h^2$.

\emph{Few centres left, $u\le h/6$.}
Choose $q=2u$ points in $J$, except $q=3$ for $u=2$.
The residual bound and the extra point at $u=1$ permit this.
Two terms of inclusion--exclusion for an outer hit, less a union
bound for $B$ meeting $T$, give
\[
 hL(T,J)\ge31q/16-2q(q-1)/h-33/32\ge2u.
\]
Check $q=2,3$ at $h=31$; for $q\ge6$ use $2(q-1)/h\le2/3$.
This argument allows overlap with $T$.

\emph{Intermediate range.}
If $h/6<u\le h/3$ then $u\ge6$, so $m\ge2^u-1\ge10u$.
Thus $am/h>155/48$. Keeping only the first event and using
\eqref{eq:variance} gives
\[
 L(T,J)\ge(1+48/155+5/h^2)^{-1}-33/(32h)>2/3.
\]
If $h/3<u<\fl{h/2}$ then $u\ge11$, so $m\ge16u^2$.
The same estimate gives
$L(T,J)\ge1-9/(31h)-5/h^2-33/(32h)>1-2/h\ge2u/h$.

\emph{Many centres left, $u\ge\fl{h/2}$.}
Use \eqref{eq:collision}. After multiplying by $h^2$ its left
side is at most $10+(51/50)h^4/m$ by \eqref{eq:variance}, with
10 replaced by 2 at $t=2$ by the additional hypothesis.
Each joint hit of a fixed first mark with another mark counts a
duplicate, so $h^2\sigma(T)\ge373(t-1)/100$. For $t=3$ count all
pairs and subtract the triple. Given the pin, the third coin is at
most $an/(h\min D_x)\le4/h$, giving $1119/100-16/h$ instead.
Here are the full comparisons:
\[
\begin{array}{c@{\qquad}c@{\qquad}c@{\qquad}c}
\toprule
t&m\text{ at least}&h^2\sigma(T)\text{ at least}&
 h^2\text{ times miss cost at most}\\
\midrule
2&100h^4&373/100&2+51/5000\\
3&100h^4&1119/100-16/31&10+51/5000\\
4\text{--}11&h^4&1119/100&10+51/50\\
\ge12&h^4/29&4103/100&10+29\cdot51/50\\
\bottomrule
\end{array}
\]
For the three size bounds use respectively $2^{h-3}-1$,
$2^{h-11}-1$ and $2^{\fl{h/2}}-1$. They hold at 31 and persist
by doubling, taking steps of two on odd indices in the last bound
(the preceding even index has the same floor). Indeed
$(h+2)^4<2h^4$. This proves \eqref{eq:saving} in every range.
\end{proof}

\subsection{The spectral step}
A strongly regular graph has constant open degree $D$ and codegrees
$\lambda,\mu$ on adjacent and nonadjacent pairs. If disconnected,
it has $\mu=0$ and is a union of equal cliques, which is impossible
at half density and gives $h\le1/c$ when $D\ge cn$. The complement
is strongly regular by counting nonneighbours; if disconnected the
original graph is complete multipartite and $h\le2$. Complete and
edgeless cases are excluded by the rank and degree conditions.

Assume both graphs connected. For adjacency matrix $Q$ and
all-ones matrix $\JJ$,
\[
 Q^2=(D-\mu)I+(\lambda-\mu)Q+\mu\JJ .
\]
If $\mu=D$ then nonadjacent vertices have identical open
neighbourhoods, giving a complete multipartite graph. Hence the
two roots on $\one^\perp$ have opposite signs. Both occur since
one restricted eigenvalue would make every off-diagonal entry of
$Q$ the same.

For either restricted eigenspace of dimension $f$ its orthogonal
projector lies in the span of $I,Q,\JJ$. Its rows in that space
have equal norm and at most two off-diagonal inner products.
Neither equals the squared norm: equality would identify rows
along all edges or all nonedges, hence everywhere by connectivity,
impossible on a nonzero restricted space. For each row $z$, multiply
the two affine forms obtained by subtracting the off-diagonal
values from $\langle z,X\rangle$. These polynomials vanish on every
other row and are nonzero at $z$. Thus $2n\le(f+1)(f+2)$ and
$f\ge\sqrt n$ for $n\ge13$, since $n+3\sqrt n+2<2n$ there.
Writing $\Lambda$ for the maximum absolute restricted eigenvalue,
the trace of $Q^2$ after removing $D^2$ and the sum of the two
roots give
\begin{equation}\label{eq:absolute}
 \Lambda^2\le D(n-D)/\sqrt n,\qquad |\lambda-\mu|\le\Lambda .
\end{equation}

\begin{proof}[Proof of Theorem~\ref{th:dense}]
The constant-codegree case is included by taking $\lambda=\mu$.
The mean codegree $D(D-1)/(n-1)$ follows by counting two-step
paths. At half density the larger relation weight is $D/(n-1)$,
so the deviation from the mean is at most $D\Lambda/(n-1)$.
In view of $n\ge2^h-1$,
\[
 |\kappa_{xy}-1|
 \le\frac{n-D}{D(n-1)}+\frac{n\Lambda}{D(n-1)}
 \le\frac{101}{100}n^{-1/4}\le5/h^2 .
\]
Indeed after multiplication by $n^{1/4}$ the two terms are bounded
by $n^{1/4}(n+1)/(n-1)^2$ and
$\frac{n}{n-1}\sqrt{(n+1)/(n-1)}$, at most $1/1000$ and
$1001/1000$ respectively.

Greedy covering leaves a vertex after $h-1$ choices, so
$n(1-(D+1)/n)^{h-1}\ge1$ and $n-D\ge n^{19/20}$. As
$\Lambda\le n^{3/4}/2$, we get
\[
 D-1-\lambda\ge D(n-D-\Lambda)/(n-1)-1
           \ge n^{19/20}/3\ge16h^3 .
\]
For two marks, adding their open codegree to $n-2D-2$ gives
$m\ge(n-D)^2/n-3-\Lambda\ge n^{9/10}/2$.
Centring the indicator of $S$ gives
$v(S)\le n\Lambda^2/(D^2|S|)$, hence
$v(M(T))\le4n^{-2/5}\le h^{-2}$ here.
The comparisons of powers of $n$ with $h$ hold at $n=2^{31}-1$,
$h=31$ and persist since
$(1+1/h)^8<2$, $(1+1/h)^{60}<2^{19}$ and $(1+1/h)^{10}<4$.
Proposition~\ref{prop:dense} applies.
\end{proof}

\subsection{An irregular criterion below half density}
To allow the density to vary, put $d=\min D_x$, $\rho=d/n$ and
$L=\rho h$; $L(T,J)$ continues to denote the saving.
Let $\Lambda=\|(I-\JJ/n)Q\|_{2\to2}$.

\begin{proposition}\label{prop:irreg}
Suppose $L\to\infty$ and, for fixed $K\ge1$, $k_0>0$,
\[
 \max D_x\le Kd,\qquad k_0\le\kappa_{xy}\le K\ (x\ne y),\qquad
 \min_{v\sim x}|N(v)\diff N[x]|\gg L\log h.
\]
Either of the following conditions implies $\Law(H)$ eventually:
\begin{enumerate}
\item $L/\log h\to\infty$ and $\max_{x\ne y}\kappa_{xy}\le1+o(h^{-2})$;
\item $\Lambda^2=O(d)$ and $\rho e^L/L^2\to\infty$.
\end{enumerate}
\end{proposition}
\begin{proof}
Let $K'$ be an integer at least $K$. Use $a=15/8$,
$b=1/(128K')$, without replacement of the initial sets.
The smallest inner coin is at least $b/(KL)$, so
\eqref{eq:eta} is smaller than every fixed inverse power of $h$.
Every two vertices have a common neighbour, whence $n-1\le K^2d^2$.
Greedy covering gives $L\le1+\log n$ and therefore $h/n=o(1)$.
Thus \eqref{eq:cal} applies.

In both cases $h/d=o(1)$. In the first, $\log h=o(\log n)$.
In the second, run $\ce{\log d/\rho}$ greedy steps and buy the
remaining at most $n/d$ vertices, giving $e^L\le e^2d$.
Thus $\rho d/L^2\to\infty$ and $h/d=L/(\rho d)=o(1)$.

Let $\theta=1/(100K')$. For $u\le\theta h$, pairing misses under
common centres gives $m\ge2u-1$. Choose $q=2u-1$ misses if $u\ge2$,
or the prescribed two points of $J$ at $u=1$, and call the chosen
set $S$. Start with an outer hit of $S$ and subtract the simultaneous
inner hits of $T$. Inclusion--exclusion gives
\[
\begin{split}
 hL(T,J)\ge{}& aq-\frac{Ka^2}{h}\binom q2-Kabqt/h\\
 &-b[S\cap T\ne\oo]-aqt/d-ht\max_x\eta_x .
\end{split}
\]
The mixed pair estimate applies at distinct points; only the extra
point can overlap. For a pin in $T$, each selected point has at most
$t$ such pins and conditional outer probability at most $a/(h\rho)$.
This explains $aqt/d$ rather than charging the entire pin event.
The pair loss is at most $a^2q/100$, the mixed loss at most
$aq/128$, and the last two terms cost $o(q)$. The result exceeds
$3q/2\ge2u$ eventually, including $q=2,3$.

If $u>\theta h$, let $j=\fl{1/\rho}$. After $u-j$ greedy steps
at least $j$ points remain, so
\[
          \rho m\ge \rho j e^{\rho(u-j)}\ge e^{\rho u-1}/2 .
\]
In case 1, $h/m=O(Le^{-\theta L})=o(h^{-2})$. The two losses
in \eqref{eq:collision} are $o(h^{-2})$ by \eqref{eq:variance},
while a fixed pair of marks contributes at least $k_0a^2/h^2$.

In case 2 apply the left-centred matrix to
$([x\in M]/s_x)_x$. Then
$v(M)\le\Lambda^2/(n\rho^2m)=O(1/(\rho m))$.
The miss cost is $O(Le^{-\rho u})$. We compare it with collisions
in three ranges.
\begin{itemize}
\item For $t\ge2/\rho$, thin the available outer coins to probability
$z=a/(KL)$. At $i$ available marks the expected excess
$iz-1+(1-z)^i$ is increasing and discretely convex. The mean
number available is at least two. Jensen's inequality with linear
interpolation gives $\sigma(T)\ge z^2$, sufficient since $\rho u>\theta L$.
\item For $1/(4K^2\rho)\le t<2/\rho$, a sum $X$ of independent
indicators with mean $v$ satisfies
$\E(X-1)_+\ge 2\E\binom X2/(2+v)$. Indeed use
$(X-1)_+=2\binom X2/X$ with zero convention and condition on each
successful pair. The conditional mean is at most $2+v$; use
convexity of the reciprocal. Given a pin, $v\le at/L$, so averaging
yields
\[
 \sigma(T)\ge\frac{k_0a^2t(t-1)}{h^2(2+at/L)}
       =\Omega\big((L^2+L/\rho)^{-1}\big).
\]
The miss cost is $O(Le^{-L})$, sufficient by case 2.
\item Otherwise, at $P\notin T$ each mark covers at most
$1+K^2\rho D_P$ open neighbours of $P$. As $\rho d\to\infty$,
at least half are missed. Off $T$ the two miss probabilities
sum to at most $2\exp(-bd/(2KL))=o(h^{-2})$ by the ordered
difference hypothesis. A fixed pair suffices again; pins in $T$
cost nothing beyond $e(T)$ as explained after \eqref{eq:collision}.
\end{itemize}
This proves the proposition.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:fixed}]
At fixed positive density the irregular assertion is case 1.
For strongly regular graphs consider any sequence of ranks tending
to infinity. The disconnected cases are excluded as above, and
\eqref{eq:absolute} and the mean codegree imply
$\max|\kappa_{xy}-1|=O_c(n^{-1/4})$.
Greedy covering gives $h=O_c(\log n)$ and eventually
$n-D\ge n^{19/20}$. Thus
$D-1-\lambda\ge D(n-D)/(n-1)-1-\Lambda\gg h\log h$.
Case 1 applies. A sequence of exceptions of unbounded rank is
therefore impossible.
\end{proof}

\section{Binary symplectic graphs}\label{sec:sym}

For $H=\Sp(d,2)$ put $n=2^d-1$, $D=2^{d-1}$ and $q=D/2$.
The graph has degree $D$ and any two distinct vertices have $q$
common open neighbours, since their linear equations are independent.
Extending a nonzero vector to a symplectic basis proves transitivity.

For $W=\langle T\rangle$ the misses are
$W^\perp\diff(T\cup\{0\})$. If $T$ dominates and $W$ has codimension
$c$, then $T$ contains the $2^c-1$ nonzero perpendicular vectors.
They span dimension $c$, and extending their span to $W$ takes at
least $d-2c$ other marks. Thus
\[
             |T|\ge d+2^c-1-2c\ge d-1 .
\]
A basis of $x^\perp$ containing $x\ne0$ attains $h=d-1$.
The Gram matrix of a clique of size $j$ is $\JJ+I$ over $\F_2$,
of rank at least $j-1$. Thus $j\le d+1$. For $d\ge6$,
$q>d+1$ rules out a clique separator: every common neighbour of
a pair on opposite sides would have to belong to it.

In fact for any ordered nonedge $p,y$ at $d\ge6$, choose
$x\in p^\perp\cap y^\perp$ outside $\langle p,y\rangle$,
possible since $d-2>2$. Extend $p,x,x+y$ to a basis of
$\langle x,y\rangle^\perp$. This $(h-1)$-set misses exactly $y$.
Hence every added edge reduces the rank. Even the graph itself
cannot be partitioned into $h$ cliques, since $(d-1)(d+1)<n$.

For $d=2$ the graph is complete: take a uniform pin and send two
from each nonempty label, zero otherwise. For $d\ge32$ apply
Theorem~\ref{th:dense}. We give exact constructions for the
remaining dimensions.

\subsection{Sampling without replacement}\label{sub:prefix}
Write
\[
             Q(N,j,i)=\binom{N-i}{j}\big/\binom Nj
\]
for the chance to avoid $i$ points in $j$ uniform draws without
replacement, with zero for an impossible avoidance. It is discretely
convex in $i$: the consecutive drops are
$\binom{N-i-1}{j-1}/\binom Nj$ for $j>0$.

We will use two prefixes of a uniform permutation, in either order.
Conditioning one prefix to avoid the marks cannot decrease the chance
that the other hits a specified set disjoint from the marks.
Indeed match the offending marks in the first prefix to distinct
nonmarks in its suffix by a uniform injection and swap them.
There are enough nonmarks whenever avoidance is possible.
The output law is invariant under permutations within each position
block and within each value class (marks and nonmarks). These
permutations act transitively on the allowed outputs, so the law is
uniform conditional on avoidance. Each selected nonmark stays put or
moves earlier. If avoidance is impossible the product lower bound is
zero. We use separate estimates for an extra point that may be a mark.

\subsection{Ordered edges in dimensions four and six}\label{sub:edge}
Choose a uniform ordered edge $P,z$, let $B=\{P,z\}$ and
$C_0=C(B)$. Extend $C_0$ to $A$ by a uniform $j$-subset of
$N[P]\diff C_0$. The respective values of $|C_0|$ are 6 and 18,
with 3 and 15 available points. Use $j=2$ at $d=4$, and $j=5,6$
with probabilities $4/5,1/5$ at $d=6$. This gives
$\E(|A|+|B|)=2n/h$, hence normalization by transitivity.
The identity $C(C_0)=B$ on all 120 and 2016 ordered edges,
respectively, gives both cross-closures.

For a fixed ordered edge the first event in \eqref{eq:saving}
requires $B$ to avoid $T$. If $C_0$ misses $J$, multiply by
$1-Q$ for a hit of the available points of $J$; otherwise the
hit is certain. The second event requires $B$ to hit $J$ and $C_0$
to avoid $T$; multiply by $Q$ for avoidance of the remaining marks.
The verifier uses adjacent coordinate pairs for the alternating
form and fixes one mark by transitivity. For $d=6,t=4$ instead fix
one of any two points of $J$: use the probability of hitting that
pair in $A$ less $8/63$ for $B$ meeting $T$. This bound is
independent of overlap. The last column is the floor of $10^6$
times the least margin over $2u/h$.
\[
\begin{array}{rrrr}
\toprule
 d&t&\text{tests}&\text{margin floor}\\
\midrule
4&2&92&38888\\
6&2&62&35041\\
6&3&1891&151664\\
6&4&62&64597\\
\bottomrule
\end{array}
\]

\subsection{Two prefixes and simultaneous completion}
For $8\le d\le30$ choose a uniform pin and adjoin the first
$\ell-1,s-1$ points of a uniform ordering of $N(P)$ to form
$B_0,A_0$. Complete simultaneously as in Section~\ref{sec:signals},
with no further enlargement. With
$R(i)=\binom{D/2}i/\binom{D-1}i$, the expected total number of
additions is
\begin{equation}\label{eq:symadd}
 E_s=(D+1-s)\{R(\ell-1)+R(s-1)\}+(s-\ell)R(s-2).
\end{equation}
Indeed an available point outside $A_0$ is added to $A$ precisely
when all $\ell-1$ draws are common open neighbours of it and $P$;
for $B$ use $s-1$ draws. At a point of $A_0\diff B_0$ only the
other $s-2$ draws are tested, since neighbourhoods are closed.
Count additions to both layers separately. The expected loss of
saving is at most $tE_s/n$ by a union bound on spoiled avoidance
and transitivity. In fact this marginal calculation only needs
constant degree and constant codegree: conditional on a given point
being adjacent to the pin, all the probabilities in
\eqref{eq:symadd} depend only on the sizes and the common codegree.

At $d=8$ use $\ell=8$, $s=64,65$; then
$72+E_{64}<510/7<73+E_{65}$. At $d=10$ use $\ell=16$, and
thereafter $\ell=1+\fl{n/h^2}$. In these latter cases take
$s=\fl{2n/h}-\ell\pm1$. At each such dimension
\[
  1<\ell<s\le D+1,\qquad
  E_s\le2D(9/16)^{\min(\ell-1,2h)}<1 ,
\]
using $(D/2)/(D-1)\le9/16$ and the finite integer comparisons.
Thus the two values of $\ell+s+E_s$ bracket $2n/h$, even if the
target is integral. Mix the completed laws linearly to obtain that
mean exactly. We check \eqref{eq:saving} at both endpoints.

Put $k=d-t$, $W=\langle T\rangle$. Then
\begin{equation}\label{eq:perp}
 |M|\ge2^k-1-\min(k,t),\qquad
 |M\cap N(P)|\ge r_k:=2^{k-1}-\min(k,t)\quad(P\notin W).
\end{equation}
Indeed if $\dim W=t-e$, the nullity of any sublist of $T$ is at
most $e$, so $|T\cap W^\perp|\le\min(t,k+2e)$. Outside $W$ the
pin pairs to one with half of $W^\perp$. Use
$2^{k-1}(2^e-1)\ge2e$ for $k\ge2$.
Write $\psi_j(i)=Q(D,j-1,i)$. When $J=M$, at a pin outside $T$
with $i,j$ open neighbours in $T,M$, the prefix coupling gives
the pre-completion lower bound
\begin{equation}\label{eq:product}
 \psi_\ell(i)(1-\psi_s(j))+\psi_s(i)(1-\psi_\ell(j)).
\end{equation}
A pin in $M$ already gives two.

\subsection{Dimension eight}
For $2\le t\le5$ choose a basis of $W$ from $T$, of size $a$.
In these coordinates take the basis vectors and all choices of
$t-a$ other distinct nonzero vectors. Enumerate all alternating
binary Gram matrices $G_0$ of order $a$, omitting those of nullity
greater than $8-a$ since the radical is contained in $W^\perp$.
Let $C_*=T\cap\ker G_0$. The $m=2^{8-a}-1-|C_*|$ missed pins
give two each; discard other pins in $W$. Each pairing vector $v$
against the basis has $2^{8-a}$ ambient preimages. For $v\ne0$
there are $2^{8-a}-|G_0^{-1}(v)|$ pins outside $W$, to which
we apply \eqref{eq:product} with
\[
 i=\#\{x\in T:v\cdot x=1\},\qquad
 j=2^{7-a}-\#\{x\in C_*:v\cdot x=1\}.
\]
The zero-pattern pins outside $W$ were counted in $M$. Collecting
$m$ and the counts by $(i,j)$ leaves respectively $2,6,15,44$
tables. Divide each sum by 255 and subtract $tE_s/255$.

At $t=6$ take $y\in M$, $z\in J\diff\{y\}$. Let
\[
 H_j=1-Q(D-\ell+1,s-\ell,j),\qquad H_*=(2H_1+H_2)/4 .
\]
At a pin outside $T$, write $j=|N(P)\cap\{y,z\}|$.
After the smaller prefix avoids $T$, either it already hits the
pair or all $j$ points remain. The first event is therefore bounded
below before completion by $(1-i(\ell-1)/D)H_j$.
Over all 256 vectors, the two pairings are independent fair bits
and $\E H_j=H_*$. Each mark contributes $H_*/2$ to $\E iH_j$
except possibly $z$ and $y+z$, whose contributions are
$(H_1+H_2)/4$ and $H_1/2$. Both are at least the ordinary
contribution since $H_2\le2H_1$. The zero vector contributes zero.
Paying also for excluded pins in $T$ gives
\[
 L(T,J)\ge\frac{n+1}{n}
 \left[H_*-\frac{\ell-1}{D}
  \left(\frac{(t-2)H_*}{2}+\frac{H_1+H_2}{4}+\frac{H_1}{2}\right)\right]
 -\frac{t(1+E_s)}n .
\]
The minimum margins over both sizes, rounded down in millionths,
are 15069, 36911, 101543, 53395 and 17664, respectively.

\subsection{Dimensions ten through thirty}
For a prefix of $j-1$ open points the unconditional point and
distinct-pair inclusion probabilities are
$a_j=(j-1)/n$ and $c_j=(j-1)(j-2)/(n(n-1))$ by the codegree.
Put $q'=2(k-1)=2u$. If $k=2,3$, choose $q'$ points in $J$,
possible by \eqref{eq:perp} and the extra-point rule. Inclusion--exclusion
and the inner union bound give
\[
 L(T,J)\ge q'a_s-\binom{q'}2 c_s-t(\ell+1)/n .
\]

For $k\ge4$, put $b=\fl{t/2}$, $f=(2^t-1)/n$. The mean of
$\psi_j(i)$ is bounded below by
\[
 P_j=\max\{\psi_j(b)+(\psi_j(b+1)-\psi_j(b))(tD/n-b),\
                           1-ta_j+bc_j\}.
\]
The line through consecutive values supports a discretely convex
function at all integers, and $\E i=tD/n$. The second estimate
groups marks into disjoint pairs and a possible singleton before
a union bound. Put $U_j=1-\psi_j(r_k)$ at $d=10$ and otherwise
\[
 U_j=1-\left(1+\frac{(j-1)r_k}{16D}\right)^{-16}.
\]
The latter is a lower hit bound: avoidance is at most
$(1-(j-1)/D)^{r_k}$, and $(1-x)^{-r_k/16}\ge1+xr_k/16$.
Discarding pins in $W$ costs at most $f$ from each mean. Thus
\eqref{eq:product} and the completion estimate give
\[
 L(T,J)\ge(P_\ell-f)U_s+(P_s-f)U_\ell-t/n .
\]
Checking both sizes for all $2\le t<h$ gives 374 rational
inequalities, the least margin exceeding $2339/10^6$.
This finishes the proof of Theorem~\ref{th:sp}.

\section{Paley graphs of every order}\label{sec:paley}

Write $n=q$ and $\chi$ for the quadratic character, with $\chi(0)=0$.
Since $-1$ is a square, adjacency is symmetric. We use the parameters
\[
 D=(n-1)/2,\qquad \lambda=D/2-1,\qquad \mu=D/2
\]
and the self-complementarity recorded by Brouwer \cite{Brouwer}.
Indeed, for distinct $x,y$,
$\sum_z\chi(z-x)\chi(z-y)=-1$ by substituting $(z-x)/(z-y)$
off $y$. Expanding $(1+\chi(z-x))(1+\chi(z-y))$ and deleting $x,y$
gives the two codegrees. Multiplication by a nonsquare interchanges
edges and nonedges. Theorem~\ref{th:dense} proves the assertion for
$h\ge31$. We now construct laws at all smaller ranks.

\subsection{Lower bounds on misses}
Every set of size less than $h$ has a common open neighbour:
take a miss of its inverse image under the complementing map and
apply that map. A residual needing two more centres thus has at
least $h$ points. Reversing strict half-covering gives
\begin{equation}\label{eq:palres}
 m\ge(h+1)2^{u-2}-1\quad(u\ge2),\qquad n\ge(h+1)2^{h-2}-1 .
\end{equation}
At $t=2$ the codegrees give $m\ge(n-5)/4$. At $t=3$ we have
\begin{equation}\label{eq:hasse}
                         8m\ge n-15-2\sqrt n .
\end{equation}
To see this, sum $\prod_{x\in T}(1-\chi(z-x))$ over $z$.
The linear terms vanish, the pair sums are each $-1$, and the
three marks contribute at most twelve in total. The absolute cubic
sum is at most $2\sqrt n$ by Hasse's theorem
\cite[Theorem~8.3]{Hasse} on the projective cubic
\[
                 W^2U-\prod_{x\in T}(Z-xU)=0 .
\]
Its unique point at infinity $[0:1:0]$ has $U$-derivative one.
An affine singularity would have $2W=0$, hence $W=0$, and then
$Z=x$ with derivative $-\prod_{x'\ne x}(x-x')\ne0$.
This works also in characteristics three and five. Counting the
affine points and the point at infinity gives the asserted
character bound. In particular $h\ge4$ for $n\ge229$.

For computation let $m_0$ be the largest applicable lower bound
above and 1, capped at 1023. In \eqref{eq:hasse} replace $2\sqrt n$
by $\ce{2\sqrt n}$ and round the resulting lower bound up to an
integer. For $n>250000$ we may instead use $\fl{n/10}$ for triples,
since $n/5\ge15+2\sqrt n$. A bound at a lower endpoint of the order
range remains valid above it by the underlying real inequalities.

\subsection{A joint estimate by weighting the pin}
Fix $m_0$ misses. Let $i,j$ count open neighbours of a uniform pin
in $T$ and in these misses respectively. Counting common open
neighbours gives
\[
 \E j=m_0D/n,\qquad
 \frac{\E ij}{\E j}\le t/2,\qquad
 \frac{\E j^2}{\E j}\le(m_0+1)/2 .
\]
For $0<c\le1$, $0<a<1$, $j>0$, the function
\[
 c^i\frac{1-(1-a)^j}{j}
            =\int_0^{-\log(1-a)}\exp(i\log c-jz)\,dz
\]
is jointly convex and decreasing in both arguments. Weighting pins
by $j/\E j$ removes the zero terms. Jensen's inequality gives
\begin{equation}\label{eq:jensen}
 \E[c^i(1-(1-a)^j)]\ge R_* c^{t/2}H(a),\quad
 R_*=\frac{2D}{n}\frac{m_0}{m_0+1},\quad
 H(a)=1-(1-a)^{(m_0+1)/2}.
\end{equation}
Endpoint cases follow by limits, with $0^0=1$.

In this section $a,b$ denote lower bounds on the \emph{conditional}
outer and inner open rates. Suppose open hits have lower bounds
$1-(1-a)^j,1-(1-b)^j$ and open avoidance has lower bounds
$(1-A_*)^i,(1-B_*)^i$. The schemes below allow the corresponding
hit and avoidance bounds to be multiplied. A pin in $T$ has $j=0$;
a pin in $M$ gives both savings. For $m_0\ge2$, if completion loses
at most $l_T$ in expectation, a lower bound for the margin
$L(T,J)-2u/h$ is
\begin{equation}\label{eq:weighted}
 R_*\{(1-B_*)^{t/2}H(a)+(1-A_*)^{t/2}H(b)\}-l_T-2u/h .
\end{equation}
There is a second lower bound. Let $\delta$ bound below the sum of
the two open pair probabilities for any distinct points. Write
$g=\E(|A|+|B|)$ after completion; translation invariance gives
point cost $g/n$. Save the duplicate hits of a fixed first mark
with each other mark in both layers, using \eqref{eq:jensen} at
$c=1$ for their hit probabilities on the misses. The margin is at
least
\begin{equation}\label{eq:paldup}
 (t-1)\delta-2+R_*\{H(a)+H(b)\}+t(2/h-g/n).
\end{equation}
In particular the last term must be retained when comparing
estimates before mixing.

\subsection{The infinite order range at ranks four to thirty}
Let $n\ge401$, $4\le h\le30$. Take $n_0$ least congruent to 1
modulo 4 satisfying $n_0\ge401$ and the order bound in
\eqref{eq:palres}. Put $D_0=(n_0-1)/2$ and set
\[
\begin{gathered}
 b=\begin{cases}1/(4h),&h=5,\\1/(2h),&h\ne5,\end{cases}
 \qquad
 E=2^{-32}\ce{2^{32}(1-b)^{\min(2000,D_0/2)}},\\
 \bar a=4/h-b,\qquad a=\bar a-2/D_0-2E,\qquad
 a_{\rm hi}=(2n/h-2)/D-b .
\end{gathered}
\]
Use independent nested open coins, inner rate $b$ and outer rate
either $a$ or $a_{\rm hi}$. Adjoin the pin and complete simultaneously.
Conditional on the pin being adjacent to $x$, a completion at $x$
requires avoiding $D-1-\lambda=D/2$ points in the inner sample.
Each unconditional addition probability is at most $DE/n$.
At the lower rate $2+D(a+b+2E)\le2n/h$, whereas the higher initial
mean is exactly $2n/h$. Indeed
$a_{\rm hi}=\bar a-(2-2/h)/D$ and the finite comparisons at $n_0$
give $b\le a\le a_{\rm hi}\le\bar a<1$ for all $n\ge n_0$.
Mix the \emph{completed laws} by their rational means to obtain
$g=2n/h$; if both means are the target either suffices.

For $m_0\ge2$ apply \eqref{eq:weighted} and \eqref{eq:paldup} to
the mixture, with
\[
 A_*=\bar a,\qquad B_*=b,\qquad l_T=tE,\qquad
 \delta=\frac{D_0-2}{2n_0}(a^2+b^2).
\]
The loss bound uses $2tDE/n\le tE$. Hits may use the lower-rate
outer sample coupled inside either endpoint, sharing the same
inner sample. Avoidance uses the upper bound on the rate. On
disjoint point sets the open tests are independent at each endpoint.

If $m_0=1$, then $u=1$. Take $y\in M$, $z\in J\diff\{y\}$. In
the coupled lower-rate sample count an outer hit at $y$ or an
outer-only hit at $z$, with inner avoidance of $T$. Among pins
adjacent to $y$ none belongs to $T$. For $z$ exclude pins in $T$
at cost at most $ta/n$; if $z\in T$ its outer-only state already
ensures inner avoidance there. In either count the average number
of other neighbouring marks is at most $t/2$ by the codegrees.
Use Jensen before deducting excluded pins. Subtract the simultaneous
hit at cost at most $a^2D/(2n)$, since both hits used the thinned
sample. Also keep the inner hit at $y$ with outer avoidance.
This gives
\begin{equation}\label{eq:palextra}
 L(T,J)\ge\frac Dn\left((2a-b)(1-b)^{t/2}
           +b(1-\bar a)^{t/2}-a^2/2\right)-ta/n-tE .
\end{equation}

Use $n_0$ for $D/n$, the pair factor, the miss bound and the
negative term $-ta/n$; the coefficient of $D/n$ in every use
of \eqref{eq:palextra} is positive. The verifier rounds each radical
$\sqrt x$ in avoidance down to
$2^{-24}\fl{\sqrt{2^{48}x}}$ by integer square root, leaving the
whole powers exact. For $H$ it uses the chord at adjacent integer
exponents, a lower bound by concavity. The
$\sum_{h=4}^{30}(h-2)=405$ tests all pass, with least margin
floor 1336 in millionths at $(h,t)=(30,2)$.

\subsection{The 38 orders from 49 through 397}
Here let $l,s$ denote \emph{open} prefix sizes, $1\le l\le s\le D$,
in a uniform ordering of $N(P)$. Adjoin $P$ to each and complete.
Put $R(j)=Q(D-1,j,D/2)$. The two expected additions are
\[
 E_A=(D-s)R(l),\qquad E_B=(D-s)R(s)+(s-l)R(s-1).
\]
Indeed of the remaining $D-1$ points just $D/2-1$ are common open
neighbours; a point in the outer prefix only has $s-1$ other
draws to test. Put $E=E_A+E_B$, $g=2+l+s+E$.

For $m_0\ge2$ use
\[
 \begin{gathered}
 a=s/D,\quad b=l/D,\quad
 A_*=\min(1,s/(D-t+1)),\quad B_*=\min(1,l/(D-t+1)),\\
 l_T=tE/n,\qquad
 \delta=\frac{D-2}{2n}\frac{s(s-1)+l(l-1)}{D(D-1)} .
 \end{gathered}
\]
The avoidance and hit estimates follow from the product formula
for $Q$, and the product lower bound follows from the coupling
in Section~\ref{sub:prefix}. There are at least $D/2-1$ common
open pins. When $n<201$ and $2\le t\le\min(3,h-2)$ we also use
all misses and the actual open counts $i,j$ for each pin.
Count two at pins in $M$, zero in $T$, and elsewhere
\[
 Q(D,l,i)(1-Q(D,s,j))+Q(D,s,i)(1-Q(D,l,j)).
\]
Average and subtract $tE/n$, then take the minimum over labels.

For $m_0=1$ define
\[
\begin{split}
 F_j(t)&=\tfrac12\{Q(D-1,j,\fl{t/2})+Q(D-1,j,\ce{t/2})\},\\
 Y_*&=(s-l)F_l(t)+lF_{l-1}(t),\\
 Z_*&=\min\{Y_*-ts/D,\ (s-l)(F_l(t-1)-(t-1)/D)\}.
\end{split}
\]
We claim
\begin{equation}\label{eq:palprefix}
 nL(T,J)\ge Y_*+Z_*-\frac{s(s-1)}{2(D-1)}
                  +\max\{-tE_B,\ lF_{s-1}(t)-tE\}.
\end{equation}
For a miss $y$, among its $D$ adjacent pins, an outer-only
position has probability $(s-l)/D$ and leaves $l$ inner draws;
an inner position has probability $l/D$ and leaves $l-1$.
The mean number of neighbouring marks is at most $t/2$. Discrete
convexity of avoidance and Jensen give $Y_*/n$ for the first
event using $y$ before completion. For the other point $z$, if
$z\notin T$ deduct at most $ts/D$ in the scaled count for excluded
pins. If $z\in T$ require an outer-only position and avoid the
$t-1$ other marks, excluding at most $t-1$ pins. This gives $Z_*$.
At most $D/2$ common pins contribute a joint hit, yielding the
subtraction in \eqref{eq:palprefix}. The first event costs at most
$tE_B$ from completion. Keeping the second event via the inner
hit on $y$ adds at least $lF_{s-1}(t)-tE_A$; we may drop it instead.

For each order and candidate rank the verifier finds $l$ and
adjacent sizes $s,s+1$ bracketing $2n/h$ by the completed means.
At each endpoint use the best applicable lower bound at each $t$.
Interpolate the bounds with the \emph{same} weights for every $t$,
those giving the required mean. The minimum mixed margin has
floor 9 in millionths at $(n,h,t,l,s)=(269,6,2,12,75)$.

\subsection{Small orders and completeness of the finite reduction}
At $n=5,9,13,17,25$ use $A=N[P]$ and let $B$ consist of $P$
and a uniform subset of the open neighbourhood, interpolating
consecutive subset sizes to mean $2n/h-D-2$. Since
$C(N[P])=\{P\}$ both cross-closures hold. At $n=5$, $h=2$
and no two-mark check is needed. The other four graphs have rank
three. Outside $T$ use $Q$ for the inner avoidance when $A$ hits
$J$, and, when $A$ avoids $T$, count the pin or a subset hit of
$J$ in the inner layer. The least margins at the four orders are
$1/9,20/117,5/21,41/165$.
At $29,37,41$ use Section~\ref{sub:edge} with mean extra size
$2n/h-2-|C_0|$, interpolating consecutive sizes. The identity
$C(C_0)=B$ is checked for every ordered edge, and all required
label and extension tests pass.

Powering primes gives 46 eligible orders below 401. For extensions
the verifier uses polynomial quotients: a nonsquare as the square of
the indeterminate in degree two, $X^3=-1-X$ at 125 and $X^4=-2-X$
at 81. A full multiplicative cycle through all nonzero elements
certifies each field. Translations and square multipliers normalize
an ordered pair of distinct marks to $0,1$ or $0,\nu$ for a fixed
nonsquare $\nu$; all other marks and all extra points range freely.
The verifier checks both codegrees. On 16140 normalized triples
it evaluates the cubic character sum and checks the derivative at
each root; equivalent types may occur more than once.

Brouwer's Paley table \cite{Brouwer} records domination numbers.
For the reduction we derive our own brackets. Exhaustion through
order 197 gives rank 2 at 5, rank 3 from 9 to 25, rank 4 from 29
to 81 and rank 5 from 89 to 197, over eligible orders. At
$229,233,241,257$ use \eqref{eq:hasse} and a dominating five-set;
for the 14 orders from 269 to 397 a six-set suffices for the upper
bound. We test every intermediate rank, including the redundant
rank-six test at 269. This gives $20+4\cdot2+14\cdot3=70$
order/rank cases for the prefix construction. The actual rank
always receives its own law, completing Theorem~\ref{th:paley}.

\section{A single random factor}\label{sec:random}

We prove Theorem~\ref{th:random}. Here $d=np$ and $\ell=\log d$,
so $\ell=\Theta(\log n)$. We use the Chernoff inequalities for
independent variables in $[0,1]$ of sum with mean $\mu$: a fixed
fractional shortfall costs $\exp(-\Omega(\mu))$ and the upper tail
at $s>\mu$ is at most $e^{-\mu}(e\mu/s)^s$. These follow by
multiplying $\E e^{zX}\le1+(e^z-1)\E X$ and optimizing the
exponential Markov bound. All high probability events below concern
$H$ alone. After fixing a good graph we estimate probabilities
under a separate, finite law of signals.

\subsection{The upper range}
For $p\ge(\log n)^{-2}$ we may even allow $1-p=n^{-o(1)}$.
Concentration and a union bound give degrees $(1+o(1))d$,
$\kappa_{xy}=1+O(\sqrt{\log n/(np^2)})$ and ordered edge
differences $\Omega(np(1-p))$, using mean $(n-2)p(1-p)$ off
the endpoints. Write $w=-\log(1-p)$. A fixed set of size
$t=\fl{(\log n)/(2w)}$ dominates with probability at most
$\exp(-(n-t)(1-p)^t)\le\exp(-(1-o(1))\sqrt n)$.
Thus $h>t$ with high probability. Greedy covering gives
$h=O((\log n)^3)$, so the codegree error is $o(h^{-2})$.
For $p\le1/2$ we have $ph=\Omega(\log n)$; for larger $p$ we
have $h\to\infty$ and $ph\ge h/2$. Hence the first alternative
of Proposition~\ref{prop:irreg} applies in both cases.

\subsection{A cutoff for the sparse range}
Assume now $p\le(\log n)^{-2}$ in \eqref{eq:range}.
We need information on the misses of all sets just below the
domination number. We use the intersection method of Bohman,
Warnke and Zhu \cite[Theorem~1 and (25)]{BWZ}. Their theorem
uses $p\ge n^{-2/3}(\log n)^3$, with expectation threshold
$1/(np)$ in (25). We give the details for a different cutoff,
conditioning the two directions of the shared edge array in turn.
Put
\[
 q_j=(1-p)^j,\qquad \tau_j=(1-q_j)^{n-j},\qquad
 F_j=\binom nj\tau_j,\qquad r=\min\{j:F_j\ge n^3\}.
\]
Here $F_j$ is the expected number of dominating $j$-sets.
We claim
\begin{equation}\label{eq:cutoff}
 pr=\ell-2\log\ell+o(1),\qquad
              \Pr(h\in\{r-1,r\})\longrightarrow1 .
\end{equation}
For $j$ nearest $(\ell-2\log\ell\pm c)/p$ with $c>0$ fixed,
$\log\binom nj\sim\ell^2/p$ by the elementary binomial bounds,
and $q_j\sim e^{\mp c}\ell^2/d$ since $p\ell=o(1)$. Hence
$\log F_j=(1-e^{\mp c}+o(1))\ell^2/p$. Monotonicity up to
these sizes gives the claimed location. In particular
$q=q_r\sim\ell^2/d$. For $2\le j\le r$, the binomial ratio is
at most one and $q_{j-1}-q_j\ge pq_j$, whence
\begin{equation}\label{eq:ratio}
 F_{j-1}/F_j\le\exp(-(n-j)pq_j)\le e^{-\ell^2/2}.
\end{equation}
Thus $F_{r-2}\le n^3 e^{-\ell^2/2}=o(1)$.

Let $X$ count dominating $r$-sets. For two $r$-sets $U,V$ meeting
in $s$ elements put $j=r-s$, and let $P_s$ be the joint domination
probability. Each vertex outside the union meets both with
probability
$H_s=1-2q+q^2(1-p)^{-s}$. First require that each vertex of
$U\diff V$ meet $V$, an event of probability $(1-q)^j$.
The $j$ independent rows of edges to $V$ now have product
Bernoulli law conditioned separately to be nonzero.

Each such row is negatively associated. For increasing $f,g$ on
disjoint coordinates, subtracting the atom at zero gives conditional
covariance
\[
 -\frac{q}{(1-q)^2}(\E f-f(0))(\E g-g(0)),
\]
where the means on the right are unconditioned. Independent blocks
preserve this property by conditioning on one block and applying
it again to the increasing conditional means. Induction bounds the
joint success probability of increasing events on disjoint
coordinates by the product of their probabilities.

For each vertex of $V\diff U$, its edges to $U\cap V$ are fresh,
and the $j$ edges to $U\diff V$ occur in distinct conditioned
rows with marginal $p/(1-q)$. Its miss probability therefore equals
\[
 (1-p)^s\left(1-\frac p{1-q}\right)^j=q(1-\zeta)^j,\qquad
                  \zeta=\frac{pq}{(1-p)(1-q)} .
\]
The reverse columns use disjoint coordinates of the negatively
associated array, and the outside tests use a separate block. Thus
\begin{equation}\label{eq:joint}
\begin{split}
 P_s&\le H_s^{n-2r+s}(1-q)^j(1-q(1-\zeta)^j)^j\\
    &\le(1+o(1))H_s^{n-2r+s}(1-q)^{2j}
      \le(1+o(1))H_s^{n-r}.
\end{split}
\end{equation}
Indeed the log correction is at most
$j^2q\zeta/(1-q)=O(n\ell^6/d^3)=o(1)$ uniformly, and
$(1-q)^2\le H_s$. This accounts for the shared undirected edges.

Let $S$ be the intersection size of two independent uniform
$r$-sets, and $\tau=\tau_r$. Then
$\E X^2/(\E X)^2=\E[P_S/\tau^2]$, with
\[
 \frac{P_s}{\tau^2}\le(1+o(1))\exp\left(
           \frac{nq^2}{(1-q)^2}((1-p)^{-s}-1)\right).
\]
We sum in three ranges.

\emph{Small intersections, $s\le1/p$.}
The exponent is at most $zs$ with $z=O(npq^2)=O(\ell^4/d)$.
For falling factorials $(n)_i$,
$\E\binom Si=\binom ri(r)_i/(n)_i\le\binom ri(r/n)^i$.
Expanding the generating function gives
$\E e^{zS}\le\exp((e^z-1)r^2/n)=1+o(1)$, since
$zr^2/n=O(n\ell^6/d^3)$.

\emph{Middle intersections, $1/p<s\le r-1/p$.}
The exponent is at most $(1+o(1))r\ell(1-p)^{r-s}$.
Up to $s=3r/4$, $r(1-p)^{r-s}/s\le rpq^{1/4}=o(1)$;
above this split it is at most $4/(3e)<1/2$.
Thus the exponent is at most $s\ell/2$ eventually.
The factorial moment bound $\Pr(S=s)\le(er^2/(ns))^s$
makes the contribution at most
$(1+o(1))\sum_{s\ge1}(O(\ell^2/\sqrt d))^s=o(1)$.

\emph{Near coincidence, $j=r-s<1/p$.}
Use $\Pr(S=s)=\binom rj\binom{n-r}j/\binom nr$.
Taking $1/F_r$ out of \eqref{eq:joint} leaves one factor
$1/\tau$, giving
\[
 \Pr(S=s)\frac{P_s}{\tau^2}
 \le\frac{(1+o(1))n^{2j}}{F_r}
     \exp\left(-\frac{(n-r)q(1-(1-p)^j)}{1-q}\right)
 \le\frac{(1+o(1))n^{2j}}{F_r}e^{-j\ell^2/3}.
\]
Here $1-(1-p)^j\ge pj/2$. The sum including $j=0$ is $o(1)$.
The normalized second moment tends to one, so Cauchy--Schwarz
proves the upper bound on $h$ in \eqref{eq:cutoff}.

\subsection{Why the endpoint is strict}
For $p=\omega n^{-2/3}(\log n)^2$ the error scale is
$n\ell^6/d^3=(\ell/\log n)^6/\omega^3$.
At $\omega=1$ the limit $1/729$ is a genuine obstruction for
this second moment. Indeed the cutoff location still holds.
The unconditioned exclusive row and column successes are increasing
events on independent bits, so their joint probability is at least
$(1-q)^{2j}$ by positive association (induct on the bits using
the covariance of the increasing conditional means). Thus
\[
 \frac{\E X^2}{(\E X)^2}
 \ge \E\left(\frac{H_S}{(1-q)^2}\right)^{n-2r+S}
 \ge 1+(n-2r)\frac{pq^2}{(1-q)^2}\frac{r^2}{n}.
\]
The last step uses $(1-p)^{-S}\ge1+pS$ and $\E S=r^2/n$.
The increment tends to $1/729$ at equality. This obstructs the
variance argument there, leaving the product inequality at that
scale undecided by the calculation.

\subsection{Counting small residuals}
We return to the strict range. For $r/2\le t\le r-1$ the expected
number of $t$-sets missing exactly $m$ points is
\begin{equation}\label{eq:counts}
 F_t\binom{n-t}{m}(q_t/(1-q_t))^m\le n^m F_t ,
\end{equation}
since $q_t=o(1)$. For $k=r-t\ge2$, the expected count with
$m<2k$ is at most $2k\,n^{2k+3}\exp(-(k-1)\ell^2/2)$ by
\eqref{eq:ratio}. The sum over $k\ge2$ is $o(1)$.
This count uses deterministic $r$, before identifying $h$.
Combining with \eqref{eq:cutoff}, with high probability
\begin{equation}\label{eq:twomisses}
 |M(T)|\ge2(h-t)\qquad(19h/20\le t\le h-2).
\end{equation}

\subsection{The law and labels away from domination}
Take $a=15/8$, $b=1/128$ in the calibration construction.
Simultaneously all degrees are $(1+o(1))d$ and the maximum codegree
is $O(np^2+\log n)=o(d)$ with high probability. Since $hp\sim\ell$,
the two conditional open rates are $(a+o(1))/\ell,(b+o(1))/\ell$.
If $|B^\circ|<bn/(3h)$, replace both initial sets by $N[P]$.
This is a rational test on the sample. The mean inner size is
$(1+o(1))bn/h$ at each pin. Both the replacement probability and
\eqref{eq:eta} are $\exp(-\Omega(d/\ell))=o(n^{-10})$, the
latter by the ordered neighbourhood differences. Thus
\eqref{eq:cal} applies. In estimating the first event of
\eqref{eq:saving} for any given label, replacement and additions
to $B$ cost $o(n^{-8})$ by a union bound. Collisions still refer
to the original open sample.

Suppose $2\le t\le19h/20$. For a sufficiently large fixed $K_1$,
if $t<K_1\log n/(np^2)$ then $np^2=O(\log n)$. At any pin
outside $T$ the number of open neighbours covered by $T$ is at most
\[
 t(1+\max\text{ codegree})=O(n(\log n)^2/d^2)=o(d/\ell).
\]
The floor on the inner size forces both sets to hit $M$.
Inside $T$ the bill already equals $e(T)=2$. Thus $\cB(T,J)=e(T)$
even when no two marks have a common neighbour.

For the longer labels, the number of vertices outside fixed $T$
with at least two neighbours in $T$ is binomial with success
probability at least $c_1\min((pt)^2,1)$ for an absolute $c_1>0$.
Count exactly two successes up to $1/p$ and use monotonicity above.
Up to $1/p$ its mean beats $t\log n$ by the required constant for
$K_1$ large; above $1/p$ the mean is $\Omega(n)$ whereas
$r\log n=o(n)$. Chernoff and a union bound give at least half
the mean simultaneously through size $r$. Two available coins
at such a pin give, for some $c_2>0$,
\begin{equation}\label{eq:rcol}
                 \sigma(T)\ge c_2\min((pt)^2,1)/\ell^2 .
\end{equation}

For fixed $T$, $m$ has law $\Bin(n-t,(1-p)^t)$. Simultaneously
with high probability
\[
 m\ge n/10\quad(t\le1/p),\qquad
 m\ge nd^{-39/40}/3\quad(1/p<t\le19r/20).
\]
Indeed the first mean is at least $(e^{-1}-o(1))n$ and
$q_r^{19/20}\gg d^{-39/40}$. Both lower means dominate $r\log n$.

Expose only edges incident to $T$, determining $M$. Pins in $M$
hit automatically. For pins outside $T\cup M$ the counts into
$M$ are conditionally independent $\Bin(m,p)$. Put $s=d/10$ or
$d^{1/40}/3$ respectively, so $pm\ge s\gg\log n$.
The chance of fewer than $pm/2$ neighbours is at most $e^{-s/8}$.
With $j=\ce{100t\log n/s}$ the union bound for $j$ deficient pins
at size $t$ is at most
\[
 n^{t+j}e^{-js/8}\le\exp(t\log n-js/16)\le n^{-21t/4}.
\]
Thus there are fewer than $100t\log n/s$ deficient pins, including
none if $j=1$. At all other outside pins the smaller sample misses
with probability at most $\exp(-\Omega(s/\ell))$. The off-$T$
cost in \eqref{eq:collision} is at most
\[
 O(t\log n/(ns))+2\exp(-\Omega(s/\ell)).
\]
Dividing the first term by \eqref{eq:rcol} gives
$O(n(\log n)^3/(td^3))$ up to $1/p$ and
$O((\log n)^4/d^{1+1/40})$ above it. Both tend to zero,
and the exponential term is smaller than any inverse power of $n$.

\subsection{Labels near domination}
For $19h/20<t<h$ it suffices to work at $r/2\le t\le r-1$.
A pin in $M$ gives two units, enough in expectation if $m\ge n/10$.
For smaller $m$ condition only on the identity of $M$ for fixed
$T$, not on rank or degree bounds. For $v\notin T\cup M$, let
$i_v,j_v$ count its neighbours in $T,M$. These pairs are independent
over $v$, with independent coordinates of laws $\Bin(t,p)$
conditioned positive and $\Bin(m,p)$: the former uses a separate
row of edges to $T$ and the latter uses fresh edges.

\emph{At least two misses.}
Define
\[
 Z_v=[i_v\le4\ell]\big(1-(1-9/(5\ell))^{j_v}\big).
\]
Its conditional expectation is at least
$(1-o(1))(1-\exp(-9pm/(5\ell)))$, since $pt\le(1+o(1))\ell$
and $q_t=o(1)$. With high probability, simultaneously for all
these $T$ with $2\le m<n/10$,
\[
 \frac1n\sum_{v\notin T\cup M}Z_v
             \ge\frac{17}{20}(1-e^{-9pm/(5\ell)}).
\]
Indeed the available fraction is at least $9/10-o(1)$.
The bounded-variable Chernoff failure probability is
$\exp(-\Omega(n\min(pm/\ell,1)))$. For $m\le\ell/p$ multiply by
the expected count \eqref{eq:counts}, at most $n^{m+3}$, before
summing: $md/\ell\gg m\log n$. For larger $m$, sum over possible
miss sets with their conditional weights and use at most $n^r$
choices of $T$ at each size.

Intersect now with the degree and rank events. At a pin with
$i_v\le4\ell$, inner avoidance of $T$ has probability at least
$19/20$ since $4b<1/20$. Independently the outer sample hits
$M$ with probability at least the parenthesized factor in $Z_v$.
Since $hp/\ell\to1$, the first event in \eqref{eq:saving} contributes
at least
\[
                \frac45(1-e^{-7m/(4h)})-o(n^{-8}).
\]
By \eqref{eq:twomisses}, $m\ge2u$, also true here for $u=1$.
For $0<x=u/h\le1/20$,
$\frac45(1-e^{-7x/2})\ge\frac45(7x/2-49x^2/8)>(5/2)x$,
which absorbs the error.

\emph{One miss.}
Here $u=1$. With high probability, for all these labels every
vertex has at most $50\ell$ neighbours in $T$ and at most $d/100$
outside vertices have more than $4\ell$ neighbours in $T$.
Under the same conditioning, the internal degrees have ordinary
binomial marginals; outside the miss the external counts are
independent positive-conditioned binomials. Their unconditioned
means are at most $2\ell$. The tail above $50\ell$ costs at most
$2(2e/50)^{50\ell}$ per vertex. For the external counts use
$pt\le(1+o(1))\ell$ and $4\log4-4+1>2$ to bound the tail above
$4\ell$ by $O(e^{-2\ell})$. Its expected count is $O(n/d^2)=o(d)$,
so exceeding $d/100$ costs $\exp(-\Omega(d))$. Multiply the two
failure bounds separately by at most $n^4$ expected labels per
size from \eqref{eq:counts}, and by another $n$ for the first
vertex bound. Both sums tend to zero.

For miss $y$ and any $z\ne y$, $|N(y)\cup N(z)|=(2-o(1))d$.
Discarding pins in $T$ costs at most $100\ell$; dropping bad
outside pins leaves at least $19d/10$ choices. At each choose an
available point of $\{y,z\}$ before drawing its coin. Require an
outer-only hit there, of probability at least $9/(5\ell)$ since
$a-b>9/5$. This already avoids the point in the inner layer if
it is a mark. Independently avoid all other marks in the inner
layer with probability at least $19/20$. Hence
\[
 L(T,\{y,z\})\ge\frac{19d}{10n}\frac9{5\ell}\frac{19}{20}
              -o(n^{-8})>2/h .
\]
The leading term is asymptotic to $3249/(1000h)$. The direct
single-miss bill follows from Lemma~\ref{lem:clip}. This proves
Theorem~\ref{th:random}.

\section{A packing criterion and a random obstruction}\label{sec:packing}

A packing is a set of vertices whose closed neighbourhoods are
pairwise disjoint. Consider the following condition on $H$: for
every oriented edge $vx$ there is a packing $T$ with
\begin{equation}\label{eq:pack}
                 N[v]\subseteq N[T],\qquad T\cap N[v]=\{x\}.
\end{equation}

\begin{proposition}\label{prop:packing}
Let $h\ge3$ and suppose \eqref{eq:pack} holds. For sender
\eqref{eq:clip}, with $P\in B\subseteq A\subseteq N[P]$ and
$\E e(x)=2/h$ at each point, all star budgets are feasible if and
only if
\begin{equation}\label{eq:fractional}
             w\ge0,\qquad (I+Q)w=\one,\qquad \sum_v w_v=h
\end{equation}
is feasible, where $Q$ is the adjacency matrix. Every such law
has $A=B=N[P]$ almost surely. Pins can have arbitrary probabilities.
\end{proposition}
\begin{proof}
On a packing $T$, $e(T)=\sum_{x\in T}e(x)$ since $N[P]$ meets
at most one mark. Take a single supplier $J=Y\diff N[v]$, which
contains the misses and has at least two elements since $h\ge3$.
The outgoing signal $e(T)$ already exhausts the expected budget.
Thus the bill equals $e(T)$ on every supported atom. At $P=v$
the supplier misses $A$, so the bill is two and $x\in B$.
Apply this at every edge of each supported pin. At isolated pins
the same conclusion $A=B=N[P]$ is automatic. Now $w_v=h\Pr(P=v)$
satisfies \eqref{eq:fractional}.

Conversely use a rational solution of \eqref{eq:fractional}, which
exists whenever the real system is feasible by rational linear
feasibility. Set $\pi=w/h$, $A=B=N[P]$. Unless $T$ meets $N[P]$,
the pin is missed and a supplier containing it sends two, giving
bill zero. Thus the mean bill is at most $2|T|/h$.
\end{proof}

The same $w$ satisfies the dual fractional packing constraints
by symmetry, hence $\gamma_f(H)=h$, where $\gamma_f$ minimizes
total nonnegative weight with $(I+Q)w\ge\one$. For a $D$-regular
graph the criterion is exactly $h=n/(D+1)$ by summing and using
uniform weights.

If the minimum degree is at least two and the girth at least seven,
then \eqref{eq:pack} holds. Take $x$ and for each other neighbour $y$
of $v$ a neighbour $z_y\ne v$ of $y$. Identifications, extra
contacts with $N[v]$, or shortcuts reducing the indicated paths
of length three or four to distance at most two create a cycle
of length at most six.

On $C_{3k+1}$, $k\ge2$, the rank is $k+1$ by the three-point
capacity bound and consecutive triples, while $\gamma_f=(3k+1)/3$.
Every point $y$ is the sole miss of $k$ marks, by tiling the other
path with triples. Hence even without normalization the direct
bill forces $\E e(y)\ge2/h$, and the singleton centre with a full
supplier forces the reverse. No neighbourhood-pinned clipped law
works on these cycles.

\begin{proposition}\label{prop:sparse}
For $H\sim G(n,p)$ with $\log n\ll d=np\ll n^{1/3}$, with high
probability no normalized neighbourhood law of
Proposition~\ref{prop:packing} exists.
\end{proposition}
\begin{proof}
The degrees are uniformly $(1+o(1))d$. A fixed $\fl{2n/d}$-set
dominates with probability $\exp(-\Omega(n))$ since the miss rate
tends to $e^{-2}$. The log count of sets is $O(n\log d/d)=o(n)$.
Thus $h>2n/d$, whereas uniform fractional weights give
$\gamma_f\le n/(1+\min D_x)<2n/d$.

We prove \eqref{eq:pack} simultaneously for all edges. The maximum
codegree is at most eight with high probability by the bound
$O(n^2(np^2)^9)=o(1)$. Between every two distinct vertices the
numbers of \emph{simple} paths of lengths three and four are
$o(d)$ uniformly. To see this, expose only the edges incident to
the two endpoints. Let $U$ be the union of their open neighbourhoods
minus the endpoints, restricting to $|U|\le3d$. Internal edges of $U$
have conditional mean $O(d^2p)$; binomial tails give
$O(\log n+d^2p)=o(d)$ such edges simultaneously. Each gives at
most two oriented three-paths. A middle vertex of a four-path
inside $U$ must meet such an edge. Outside $U$ and the endpoints,
a middle vertex needs two distinct neighbours in $U$. The binomial
count has mean $O(nd^2p^2)=O(d^4/n)$, and is simultaneously
$O(\log n+d^4/n)=o(d)$. Intersect now with the codegree event:
each middle vertex permits at most $8^2$ four-paths.

Fix $vx$ and use as indices only
\[
                        Y_v=N(v)\diff N[x].
\]
The point $x$ already covers $N[v]\diff Y_v$. The exclusion of
common neighbours is essential: if $v,x,y$ form a triangle then
every neighbour of $y$ is within distance two of $x$, and
$y,z,y,x$ is not a simple path. In this regime triangles occur
with high probability: their count has mean asymptotic to $d^3/6$
and variance $O(d^3+n^4p^5)$ by counting pairs sharing an edge.

For each $y\in Y_v$ start with $N(y)\diff N[v]$, at cost
$1+|N(y)\cap N(v)|$. Remove vertices $z$ adjacent to any other
$y'\in N(v)$, including $x$, then those within distance two of $x$.
Every first deletion gives a simple path $y,z,y',v$. Every remaining
deletion gives a simple path $y,z,a,x$ with $a\ne y$ because
$y\not\sim x$. Different deleted vertices give different paths.
The resulting pools are private to their indices in $N(v)$,
pairwise disjoint and each of size $(1-o(1))d$.

Choose independent uniform representatives. For fixed indices a
conflict at distance at most two gives a simple three- or four-path
between the indices: privacy prevents an intermediate vertex from
being either index. Distinct conflicting pairs give distinct paths.
The probability of a conflict for this index pair is therefore
$o(d)/((1-o(1))d)^2=o(1/d)$. Each event depends only on its two
choices, with dependency degree at most $2|Y_v|$. The symmetric
Lov\'asz local lemma applies since
$e\,p_{\rm bad}(2|Y_v|+1)=o(1)$, with $p_{\rm bad}$ the maximum
pair probability. With fewer than two pools no constraint is needed.
The representatives together with $x$ give \eqref{eq:pack}.
Proposition~\ref{prop:packing} now proves the result.
\end{proof}

This failure for $p\ll n^{-2/3}$ with $np\gg\log n$ concerns the
normalized neighbourhood rule. The gap to \eqref{eq:range} is
logarithmic in the density.

\section{Widened pins fail at every rank from four}\label{sec:lifts}

We next drop normalization and use the wider restriction
\eqref{eq:wide}. A price is a positive integer multiplier on a
single-supplier star. We construct a finite inequality on a base
graph that survives the addition of arbitrarily many pendant pairs.

\subsection{Prices and tight sums}
Let the base graph have vertex set $Y$, rank $r\ge4$, critical
set $E$ and $K=Y\diff E$. Use the rows from Section~\ref{sub:wide}.
Write $b_y$ here for the doubled bill at centre $\{y\}$ with
supplier $M(\{y\})$, of size at least $r-1$. Consider two kinds
of auxiliary sums:
\begin{enumerate}
\item For each $y\in E$, take $b_y$ and a direct one-miss bill
$2-e(y)$ from a witness for $y$.
\item For every $T$ with $|M|=r-|T|\ge2$, $T\ne\oo$, take
$\cB(T,M)+\sum_{y\in M}b_y$.
\end{enumerate}
Each sum is at least two, since $b_y\ge e(y)$ and
$\sum_{y\in M}e(y)\ge e(M)$. In the second type no two misses
have a common closed centre, or one could add that centre and
all other misses to dominate with $r-1$ marks. Adding all but one
miss therefore witnesses criticality of the last. In both types
some supplier lies wholly in $E$. The combined doubled budget of
each sum at mass $r$ is $2r$, forcing equality on every supported
atom of a feasible law.

Take rows $(T_j,J_j)$ priced by $v_j$, and an integer threshold
$D>0$ such that on every atom satisfying the auxiliary equalities
the priced doubled bill is at least $D$. Suppose
\begin{equation}\label{eq:price}
 C_0=2\sum_j v_j|T_j|<rD,\qquad
                  2\sum_{j:J_j\subseteq E}v_j\ge D.
\end{equation}
Add $D$ copies of each of the $l$ auxiliary sums. The threshold
becomes $D'=D+2lD$ on \emph{every} allowed atom: if an equality
fails, its integer excess pays at least $D$ after multiplication.
The new budget is $C'=C_0+2rlD<rD'$ and
$2\sum_{j:J_j\subseteq E}v'_j\ge D'$. In particular the original
graph fails the wide test.

\begin{lemma}[Lifting a price]\label{lem:lift}
Assume also that the base is connected, $K\ne\oo$, no $r-1$
vertices dominate $E$, and every vertex belongs to some minimum
dominating set meeting $K$. For each $k\ge1$ there is a connected
graph of rank $r+k$ failing the wide test, with maximum degree
bounded independently of $k$.
\end{lemma}
\begin{proof}
Add pairs $w_i,z_i$, $1\le i\le k$, with $z_i$ a leaf at $w_i$.
For $k=1,2$ join each $w_i$ to all of $K$. For $k\ge3$ make
the $w_i$ a cycle and join $w_1$ to $K$. These are the only
new edges. The maximum degree is at most
$\max\{\Delta(H)+2,|K|+3\}$ for base $H$.
Each leaf forces one choice in its own pair, and no new vertex sees
$E$, which requires $r$ old marks. A minimum old set and all leaves
$Z=\{z_i\}$ suffice, so $h=r+k$.

Each old one-miss witness extends by arbitrary choices of one point
per new pair. Old pins therefore retain the old exclusions on old
points, and no new pin admits an old critical point in $A$.
Also $W_{z_i}$ consists of every vertex outside its own pair.
To see this, omit pair $i$, take an old minimum set and make one
choice in every other pair so that $w_i$ is covered. For $k=1,2$
use a minimum set meeting $K$ and containing any prescribed old
vertex. For $k\ge3$ use a neighbouring hub on the cycle, switching
to the other neighbour if a prescribed leaf conflicts. This works
also on a triangle. The omitted pair is excluded from $W_{z_i}$
because its members cover $z_i$.

Thus an old pin admits no leaf and no pin admits more than one.
The singleton and direct budgets at each leaf force
$\E e(z_i)=2/h$, hence $\E e(Z)=2k/h$. Lift each priced row,
including the added sums, to centre $T_j\cup Z$ with the same
supplier $J_j$. The leaves cover exactly the new part. Subtract
$e(Z)$ per row from its doubled bill. At an old pin this leaves
the bills of a legal base atom. At a new pin all residuals are
nonnegative: ordinary rows charge at least $e(Z)$, and direct
rows charge two since their supplier is old and critical.
Every supplier wholly in $E$ gives residual $2-e(Z)$ at a new pin.
Thus in either case the weighted residual is at least
$(2-e(Z))D'/2$. Its expectation is at least $rD'/h$,
whereas the lifted budgets after subtraction allow only
$C'/h<rD'/h$.
\end{proof}

The failure persists under edge additions preserving the rank:
an old one-miss witness cannot lose its miss without dominating,
and each old star remains admissible. The degree bound refers to
the constructed lifts before arbitrary edge additions.

\subsection{Eleven finite bases}
The graph identifiers below index the neighbourhood and price
tables supplied with the paper. In the last column $D_E$ is
twice the price of suppliers wholly in $E$ before adding the
auxiliary sums.
\[
\begin{array}{rrrrrr}
\toprule
\text{graph}&n&r&D&C_0&D_E\\
\midrule
518 &22&5&60&294&110\\
633 &25&5&10000&49138&14564\\
843 &27&5&10000&49134&12278\\
932 &24&5&884&4294&1260\\
992 &17&4&7634&30268&10308\\
1294&15&4&16&62&28\\
1355&22&5&10000&49724&14162\\
1526&24&5&986&4824&1548\\
1564&15&4&24&94&34\\
1730&28&5&1000&4994&1474\\
1795&22&5&140&676&252\\
\bottomrule
\end{array}
\]
We explain the finite lower-bound proof. Enumerate the nonempty
centres of sizes below $r$, computing misses and witness unions.
The verifier checks that each misses a critical vertex, and finds
minimum sets meeting $K$ whose union is $Y$. This proves the rank
and the structural hypotheses. For each possible pin branch on
the three levels at each point within its cap in \eqref{eq:wide}.
The first auxiliary equality requires $b_y=e(y)$ for critical $y$.
If $y\notin B$, $A$ must meet $M(\{y\})$; if $y\notin A$, $B$
must meet it. The second equality requires
\[
 \sum_{y\in M}e(y)=e(M),\qquad e(T)+e(M)\le2 .
\]
Thus at most one miss belongs to $A$, and a point of $A$ on
either side excludes $B$ on the other. These are necessary
exclusions. At a partial assignment, lower-bound each ordinary
bill using the already forced levels at $T$ and all still possible
levels at $J$; for a direct row use only the latter. A branch
ends if an exclusion is violated or the weighted lower bound
reaches $D$. No cheaper leaf remains. The 319321 reconstructed
rows give the eleven strict inequalities \eqref{eq:price}.
Together with Lemma~\ref{lem:lift} and the rank-four bases,
this proves failure of \eqref{eq:wide} on connected graphs
of uniformly bounded degree at every rank $h\ge4$.

\section{A strict separation for directed signals}\label{sec:separation}

\begin{proposition}\label{prop:separation}
On each of the rank-four graphs 1564, 1294 and 992 the unrestricted
test \eqref{eq:lp} has a rational solution of mass four, although
the wide clipped test \eqref{eq:wide} is infeasible. Graph 992
admits a law on its original seventeen vertices with 81 atoms.
\end{proposition}

The closed neighbourhoods, in order starting at vertex zero with
bit $i$ representing vertex $i$, are as follows.
\begin{center}
\small
\begin{tabular}{r@{\quad}l}
\toprule
1564 & \texttt{23541,34,17117,24092,22397,4659,32341,7045,}\\
     & \texttt{26001,13053,7512,7369,24313,9024,20829}\\
1294 & \texttt{8193,3826,31220,5832,29686,20086,29950,26078,}\\
     & \texttt{16788,21050,17642,6182,23132,24789,30708}\\
992  & \texttt{30995,6579,36228,16456,34355,60402,115048,62118,}\\
     & \texttt{56167,9136,64532,126247,112003,97953,60905,56820,79936}\\
\bottomrule
\end{tabular}
\end{center}
A second calculation of the wide obstruction enumerates the whole
outer set first, then every inner set satisfying the necessary
exclusions above, on the original graphs. The numbers of pinned
triples tested, minimum priced bills and gaps are
\[
\begin{array}{rrrrr}
\toprule
\text{graph}&\text{triples}&D_{\min}&C_0&4D_{\min}-C_0\\
\midrule
1564&12106&24&94&2\\
1294&10016&16&62&2\\
992&170250&7634&30268&268\\
\bottomrule
\end{array}
\]
The gaps are strictly positive. We now describe the directed tables
and the finite proof that they pay \emph{all} admissible stars.

\subsection{Leaf budgets and atom data}
Write $R_0$ for a block to remove, $O=Y\diff R_0$,
$P_0=Y\diff N[R_0]$, $r=4-[R_0\ne\oo]$. Here $P_0$ is a set
of possible pins, not the sampled pin $P$.
\[
\begin{array}{rcrrrr}
\toprule
\text{graph}&R_0&|O|&|P_0|&r&\text{stored atoms}\\
\midrule
1564&N[1]=\{1,5\}&13&9&3&85\\
1294&N[0]=\{0,13\}&13&8&3&131\\
992&\oo&17&17&4&81\\
\bottomrule
\end{array}
\]
If $R_0\ne\oo$ add one atom of mass one on the original graph
sending $2[X\cap R_0\ne\oo]$ to every destination. A centre
disjoint from $R_0$ must be supplied its leaf, and pays zero.
Otherwise the bill is at most $2|T\cap R_0|$. In the stored
atoms intersect both endpoint labels with $O$, and now write
$M(T)=P_0\diff N[T]$. No removed point sees $P_0$, so every
original star projects to a star with $M(T)\subseteq U$.
The projected and leaf budgets add to the original budget.
Graph 992 uses neither projection nor leaf atom.

The accompanying integer table gives a denominator $L$ and rows
$(B,A,P,w_0,\ldots,w_{n-1},v)$, omitting the $w_i$ on 1564.
Sets are bit masks, including the one-bit pin.
Each mass is $rv/L$ with $v>0$ and $\sum v=L$.
We have $P\in P_0$ and $P\in B\subseteq A\subseteq O$.
In all three rules the pin sends two whenever present in the
sender, and outgoing signals never exceed $e(X)$.
Empty centres are free, since the union contains their pin.
Centres of size at least $r$ can pay all stored atoms in full.
Every nonempty light centre $0<|T|<r$ has $|M(T)|\ge r-|T|$
by direct enumeration.

\subsection{The three sender rules}
On 1564 use \eqref{eq:clip} after projection. The table verifies
$P\notin T$ whenever $M(T)=\{y\}$ and $y\in A$ at a light centre.
Thus the direct bill is $2-e(y)$. For $|U|\ge2$ use
$\cB(T,U)$, testing just the minimal unions as in
Section~\ref{sub:wide}. The 91 light centres give 547 tests.

For 1294 and 992 take the maximum of $2[P\in X]$ and the following
request from a receiver $S$ to a sender $X$. The request is zero
if $S=\oo$, $|S|\ge r$, or $P\in M(S)$. Otherwise use two rules:
\begin{itemize}
\item A light receiver is \emph{dynamic} if $|S|\ge2$ and
$|M(S)|=1$, or, on 992 only, if $|S|=2$ and $|M(S)|\le3$.
Put $c(S)=\min(e(S),2-e(M(S)))$. Request $\min(e(X),2-c(S))$.
\item At every other light receiver put
$k=\min(e(M(S)),2-e(S))$. If $k=0$ request zero. Otherwise
choose $z\in M(S)$ of level at least $k$ and request $k[z\in X]$.
For $S=\{i\}$ the one-bit witness is $w_i$ in original numbering.
For larger $S$ use the least vertex in $M(S)\cap B$ when $k=2$,
or in $M(S)\cap A$ when $k=1$.
\end{itemize}
At an ordinary light centre every needed witness is supplied, or
the missed pin is supplied. Thus $\cB(T,M(T))$ bounds the bill.
At a dynamic centre the exact incoming maximum is
\[
 I(T,U)=\max\{2[P\in U],\min(e(U),2-c(T))\}.
\]
Indeed maxima commute with a fixed ceiling, and a missed pin
already belongs to $U$. For fixed union one can include all its
subsets as suppliers simultaneously: the incoming value stays
fixed and the outgoing maximum cannot decrease. Only the pin
and nonempty light subsets can contribute. The comparison is
\begin{equation}\label{eq:dyn}
 r\sum_{\rm atoms}v\max\left\{2[P\in T],\
    \max_{\substack{S\subseteq U\\0<|S|<r}}F(T,S),\
                   2-I(T,U)\right\}\le2L|T|.
\end{equation}
Since $c(T)\le e(T)$ the envelope $\cB(T,U)$ still bounds the bill.
At each dynamic centre start with $U=M(T)$, even for a singleton.
If the weighted envelope fits the budget, every extension fits.
Otherwise test \eqref{eq:dyn} and recurse by adding free bits in
increasing order. This uses monotonicity of the envelope, not of
the actual bill. A pruned node with $j$ remaining free bits counts
$2^j$ unions. For each centre the verifier checks that this count plus the
number of explicitly evaluated nodes equals $2^{|O|-|M(T)|}$.
\[
\begin{array}{rrrrrr}
\toprule
\text{graph}&\text{ordinary}&\text{dynamic}&
 \text{unions}&\text{tests of \eqref{eq:dyn}}&\text{pruned roots}\\
\midrule
1294&53&38&155648&994&3088\\
992&655&178&10158080&2446&11301\\
\bottomrule
\end{array}
\]
The enumeration uses two atom masks per signal, for thresholds
one and two. If the incoming masks are $i_1,i_2$, the deficit
masks are $\neg i_2,\neg i_1$. Taking unions with the outgoing
masks and summing the two weighted counts computes the maximum
in \eqref{eq:dyn}. All comparisons hold. Taking $rv$ copies of
each stored pair and $L$ of the leaf pair when present gives
$\PAL_{2L}$, with $8L$ outputs. This proves
Proposition~\ref{prop:separation}.

\subsection{Why simultaneous suppliers matter}
On 992 take $T=\{4,6,7\}$, $M(T)=\{11\}$ and $U=\{5,11\}$.
With $L=51463521532392456016$, direct evaluation on all 81 atoms
gives the following excesses of the \emph{undoubled} total bill
over three, multiplied by $L$:
\[
\begin{array}{lr}
\toprule
\text{supplier family or estimate}&\text{scaled excess}\\
\midrule
\{U\}&-3284019544578743864\\
\{\{5\},\{11\}\}&-1441151894976147344\\
2^U\ \text{simultaneously}&0\\
\text{envelope }\cB(T,U)&+11394006343071871004\\
\bottomrule
\end{array}
\]
Both bundling alone and splitting alone understate the worst bill.
Using only the envelope would reject the law. Thus the separation
depends on how the same atom responds to different destinations.

\section{Reproducing the finite proofs}\label{sec:replay}

Run \texttt{python -B verify\_certificates.py} beside
\texttt{certificates\_data.json}. The program uses integers and
rational arithmetic. The data consist of the eleven closed
neighbourhood arrays, sparse prices and the three lists of atoms.
For prices order the nonempty centres by increasing size below
the rank, then lexicographically by vertex tuple. At a unique miss
list the direct row first, followed by all extensions in increasing
order of the extra point. Otherwise list just the miss set.
Each price entry is a multiplier and a zero-based row index.

The verifier constructs the fields, computes the prefix margins,
enumerates symplectic types and proves the price bounds. It also tests the
extraction on all four-vertex graphs, a nonuniform pin law after
deleting one edge of $P(13)$, and the conditional distributions
used for the random factor. For the packing construction a triangle
with an eight-cycle through each vertex has 54 oriented edges.
All admit private representatives with the stated index set;
putting a common neighbour back into that set leaves an empty
pool. The flag \texttt{--mutate} performs this negative check.

The uniform law is a sufficient condition involving one factor
alone. Its neighbourhood version and the wider clipped version
have different obstructions. Whether unrestricted directed tables
always attain mass $\gamma(H)$, and whether Vizing's inequality
holds for every pair, remain open.

\end{document}